\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{mathtools,amsmath,amsthm,amsfonts,amssymb,enumitem,braket,xcolor,booktabs}
\usepackage{microtype,xspace,etoolbox,needspace,hyperref}

\usepackage[backend=biber,style=alphabetic,maxbibnames=99]{biblatex}
\usepackage[capitalise,noabbrev]{cleveref}
\allowdisplaybreaks[1]
\newcommand{\defeq}{\coloneqq}
\newcommand{\of}[1]{\left( #1 \right)}
\newcommand{\ofc}[1]{\left\{ #1 \right\}}
\newcommand{\ofb}[1]{\left[ #1 \right]}

\newcommand{\sdp}{\mathrm{SDP}}
\newcommand{\proj}{\mathrm{Proj}_1}
\newcommand{\opt}{\mathrm{OPT}}
\newcommand{\QMC}{\textnormal{\scshape Quantum MaxCut}\xspace}
\newcommand{\lmax}{\lambda_{\mathrm{max}}}
\newcommand{\E}{\mathbb E}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\ratio}{0.757}
\newcommand{\req}{\pi^{\mathrm{req}}}
\newcommand{\alg}{\mathrm{ALG}}
\newcommand{\one}{\mathbf 1}
\newcommand{\angles}{\mathcal E}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}
\newtheorem{algorithm}{Algorithm}
\crefname{algorithm}{Algorithm}{Algorithms}
\hypersetup{colorlinks=true,linkcolor=blue,filecolor=magenta,urlcolor=blue,citecolor=violet, pdftitle={A 0.757-Approximation for Quantum MaxCut}}

\begin{document}

\title{A 0.757 Approximation for Quantum MaxCut}
\author{
  Eunou Lee\thanks{Korea Institute for Advanced Study}
  \and
  Ojas Parekh\thanks{Sandia National Laboratories}
  \and
  James Sud\thanks{University of Chicago, jsud@uchicago.edu}
}

\date{}
\maketitle

\begin{abstract}
    We give a classical $\ratio$--approximation algorithm for \QMC, beating the previous--best $0.614$. The algorithm uses an upper bound on the maximum energy based on the first level of the projector hierarchy of Takahashi et al. The lower bound is the better of 1) a tensor product of singlet states on a maximum weight matching and 2) a circuit of commuting $XX$ gates followed by single-qubit rotations. The improvement comes from two new ingredients. First, the algorithm chooses the strength of the entangling gates using \emph{global} information from the SDP, rather than the SDP value of a single edge. Second, the analysis constructs a distribution over matchings, such that the probability any edge belongs to a matchings makes up for any loss in the quantum circuit.
\end{abstract}

\paragraph{AI Methodology.}
The following document is a technical note, written primarily with AI. The purpose is to make available our algorithm, both so that it can be formally verified, and so that further improvements can be made. As such, we have made minimal efforts at exposition. For a more in-depth exposition on \QMC, see \cite{gharibian2019}. For an up-to-date webpage on state-of-the-art algorithms and analyses, see this reference \href{https://marwahaha.github.io/quantum-maxcut-reference/}{page}. We intend to release a manuscript discussing the current state of \QMC (including this result and potential future near-term advancements) shortly.

We follow the format proposed by the September 2026 working group at the Simons Institute.\footnote{September 2026 Working Group,\href{https://simons.berkeley.edu/AITCSreport?inline=}{\emph{AI and TCS: The Next Six Months}}, Simons Institute for the Theory of Computing}

\begin{center}
    \renewcommand{\arraystretch}{1.12}
    \begin{tabular}{@{}l@{\hspace{3em}}c@{}}
        \hline
        \textbf{Activity} & \textbf{AI used} \\
        \hline
        Asking the research question  & No  \\
        Coming up with the approach   & Yes \\
        Proof development             & Yes \\
        Writing and exposition        & Yes \\
        Checking for bugs             & Yes  \\
        Other supporting tasks        & Yes \\
        \hline
    \end{tabular}
\end{center}

\paragraph{Details.}
This work began with a series of conversations between the authors and various AI models (Claude Fable 5.2 and ChatGPT Astra 6.2) on improving the approximation ratio of the \QMC problem. The authors originally obtained an improvement in the approximation to $0.71$ by prompting the models to design an algorithm based on a new approach for quartic fermionic Hamiltonians \cite{parekh2026}. This improvement was enabled by a new SDP, which bounds the maximum quantum energy in terms of a nonlinear function of the maximum product state energy and the maximum weight matching.

With the release of Astra 6.3, a query to further improve the approximation yielded a $0.74$-algorithm based on the second level of the Projector hierarchy of Takahashi et al \cite{takahashi2023}. The authors then asked Astra 6.3 to simplify the proof, and to determine if a similar result can hold using the first level of the hierarchy. Astra 6.3 then found the algorithm in its present form, which uses a subset of the constraints from the first level.

The authors then iteratively used Astra 6.3 to write and improve the manuscript. The title, abstract, and AI methodology section were all written entirely by the authors. The authors lightly edited the text of the main body.

\section{Introduction}\label{sec:intro}

Let $G=(V,E,w)$ be a graph on $n$ vertices with nonnegative rational
weights. Set $w_{ij}=0$ on non-edges let $W\defeq\sum_{i<j}w_{ij}$.
Write $X_i,Y_i,Z_i$ for the Pauli operators on qubit $i$ and let
$\ket{\psi^-}=(\ket{01}-\ket{10})/\sqrt2$. The \QMC Hamiltonian is then given by
\begin{align*}
 h_{ij}&\defeq \frac{I-X_iX_j-Y_iY_j-Z_iZ_j}{2}
        =2(\ket{\psi^-}\bra{\psi^-})_{ij},&
 H_G&\defeq\sum_{i<j}w_{ij}h_{ij}.
\end{align*}
The \QMC problem is to find a state of large energy \cite{gharibian2019}. We denote the maximum energy by
$\opt(G)\defeq\max_{\norm{\psi}=1}\bra{\psi}H_G\ket{\psi}=\lmax(H_G)$. We show

\begin{theorem}\label{thm:main}
    There is a classical algorithm that for all graphs $G=(V,E,w)$, outputs a circuit preparing a state $\ket\psi$ with
    \begin{align*}
     \bra\psi H_G\ket\psi
     \ \ge\ \ratio\,\proj(G)\ \ge\ \ratio\,\opt(G),
    \end{align*}
    where $\proj$ denotes the first level of the projector hierarchy of
    Takahashi et al.~\cite{takahashi2023}. The output energy can be
    evaluated classically to inverse-polynomial accuracy in polynomial time.
\end{theorem}

The algorithm is described in \cref{sec:algorithm} and follows
the relax-and-round framework of semidefinite programming (SDP).
Our relaxation, described in \cref{sec:sdp}, uses a subset of the
constraints from the first level of the projector hierarchy of
Takahashi et al.~\cite{takahashi2023}, which is an instance of the
NPA hierarchy~\cite{navascues2008}. In particular, we use star and
triangle constraints previously studied in
\cite{lee2022,parekh2022,lee2024}. We round the SDP solution in two
ways: using a quantum circuit and a maximum-weight matching.
Both approaches have been developed in prior work
\cite{gharibian2019,anshu2020,parekh2021,parekh2022,jorquera2024,
apte2025,gribling2025,apte2025b,bakshi2026}, with our circuit
construction most closely following \cite{lee2022,king2023}
and our matching analysis building on
\cite{lee2024,gribling2025}. 
We prove \cref{thm:main} in \cref{sec:analysis}, where we state
the main lemmas and show how they fit together, deferring the
more technical proofs to the appendix.

\section{SDP relaxation}\label{sec:sdp} 
Write $P_{ij}=h_{ij}/2$ for the singlet projector. Our SDP returns pseudo-expectation values $q_{ij}$, representing the SDP energy of $h_{ij}$. Level one maximizes
$\sum_{i<j}w_{ij}q_{ij}$ over moment matrices $M\succeq0$ indexed by $I$ and the $P_{ij}$~\cite[Definitions III.5 and III.10]{takahashi2023}.
We can take the real part of $M$ without changing the objective.
The resulting constraints are
\begin{align}
 M_{I,I}&=1,\qquad M_{I,ij}=M_{ij,ij}=\frac{q_{ij}}{2},\notag\\
 M_{ij,i\ell}&=\frac{q_{ij}+q_{i\ell}-q_{j\ell}}{8}
 \qquad(i,j,\ell\text{ distinct}).\label{eq:moments}
\end{align}
Entries for disjoint pairs are free subject to positive semidefiniteness.
For a physical state these equations follow from $P_{ij}^2=P_{ij}$ and
$P_{ij}P_{i\ell}+P_{i\ell}P_{ij}=\tfrac12(P_{ij}+P_{i\ell}-P_{j\ell})$.

\paragraph{The relaxation we solve.}
For each vertex $i$, keep the principal submatrix indexed by $I$ and
the projectors on pairs incident to $i$. We call this collection of
pairs the star at $i$. We also keep two inequalities on every triple.
This avoids introducing any moments for disjoint pairs.

Let $q$ be symmetric with zero diagonal. Put $B_{ij}=1-2q_{ij}$, including $B_{ii}=1$,
and let $b_i=Be_i$ be column $i$ of $B$. Define
\begin{align}
 \sdp(G)=\max_q\quad &\sum_{i<j}w_{ij}q_{ij}\notag\\
 \text{subject to}\quad &0\le q_{ij}\le 2 &&(i\ne j),\label{eq:box}\\
 &S_i\defeq B+4\diag(q_{i1},\ldots,q_{in})-b_ib_i^\top\succeq0
                       &&(i\in V),\label{eq:star}\\
 &q_{ij}+q_{i\ell}+q_{j\ell}\le3 &&(i,j,\ell\text{ distinct}),\label{eq:triangle}\\
 &(q_{i\ell}-q_{j\ell})^2\le3q_{ij}(2-q_{ij})
                       &&(i,j,\ell\text{ distinct}).\label{eq:ellipse}
\end{align}
The star constraint \eqref{eq:star} is the Schur complement of the top
left entry in the affine matrix
\begin{align*}
 \begin{pmatrix}
  1&b_i^\top\\ b_i&B+4\diag(q_{i1},\ldots,q_{in})
 \end{pmatrix}\succeq0 .
\end{align*}
The quadratic triangle constraint \eqref{eq:ellipse} is a disk constraint
on $(1-q_{ij},(q_{i\ell}-q_{j\ell})/\sqrt3)$, so this is an SDP.

\begin{lemma}[Comparison with level one]\label{lem:sdp}
$\sdp(G)\ge\proj(G)\ge\opt(G)$.
\end{lemma}
\begin{proof}
Every state gives a moment matrix by taking real parts of the
expectations of products. Conversely, use a feasible $M$ as a Gram
matrix and denote the vectors by their operator labels. The two indices
$I,P_{ij}$ give \eqref{eq:box}. Set $D_{ij}=I-4P_{ij}$ and $D_{ii}=I$.
By \eqref{eq:moments}, $\langle I,D_{ij}\rangle=B_{ij}$ and
$\langle D_{ij},D_{i\ell}\rangle=B_{j\ell}$ for distinct $i,j,\ell$.
Also $\|D_{ij}\|^2=1+4q_{ij}$. Thus $S_i$ is the Gram matrix of
$D_{ij}-B_{ij}I$ as $j$ varies.

On a triple put $s=q_{ij}+q_{i\ell}+q_{j\ell}$. The sum of the three
vectors $h_{ab}=2P_{ab}$ has squared norm $3s$ and inner product $s$ with $I$, so
$s^2\le3s$. This proves \eqref{eq:triangle}. Also $I-h_{ij}$ and
$h_{i\ell}-h_{j\ell}$ are orthogonal with squared norms $1$ and $s$.
Projecting $I$ onto their span gives
$(1-q_{ij})^2+(q_{i\ell}-q_{j\ell})^2/s\le1$ for $s>0$.
Use $s\le3$ to get \eqref{eq:ellipse}. If $s=0$ all three scores vanish.
\end{proof}

\section{Algorithm}\label{sec:algorithm}

We use a random projection to describe the circuit state.
\Cref{lem:det} makes this choice deterministic. If $W=0$, return $\ket{0^n}$. Otherwise let
$\epsilon=10^{-6}$ and write $t_+=\max\{t,0\}$.

\begin{algorithm}\label{alg}
\textbf{Matching state.}
Find a maximum weight matching $M^*$, place a singlet on each of its
edges, and set every unmatched qubit to $\ket0$. Write $\ket{\psi_M}$
for this state.

\medskip
\noindent\textbf{Circuit state.}
Find a feasible solution of \cref{sec:sdp} within $\epsilon W$ of
optimal with $0<q_{ij}<2$ for $i\ne j$. Use this solution as follows.
\begin{enumerate}[leftmargin=*,itemsep=4pt]
 \item \emph{Choose the entangling gates.} Set
 \begin{align}
  k&=9.5,\quad \gamma=0.333271,\quad C=4(k+1)/k,\notag\\
  T&=B(B+kI)^{-1},\qquad h_i=T_{ii},\qquad f=k-4.\label{eq:T}
 \end{align}
 For every $i<j$, including nonedges, set $a_{ij}\in[0,\pi/2)$ by
 \begin{align}
    v_{ij}&=\gamma C\min\{k-4q_{ij},f\}(-T_{ij})_+^2,
    &\cos a_{ij}&=e^{-v_{ij}}.\label{eq:gate}
 \end{align}
 Apply $\prod_{i<j}\exp(\ii a_{ij}X_iX_j/2)$ to $\ket{0^n}$.
 These gates commute. Their strengths depend on the full SDP solution
 through $T_{ij}$, even when $q_{ij}$ is fixed.
 \item \emph{Choose a direction for each vertex.} Set
 \begin{align}
   c(u)&=1.502027+0.360183(u-0.04),\qquad c_i=c(h_i).\label{eq:c}
 \end{align}
 Let $u_i$ be row $i$ of $(B+\diag(c_1,\ldots,c_n))(B+kI)^{-1/2}$,
 normalized to unit length and viewed as a column vector. Take one
 $2\times n$ matrix $\Gamma$ of independent standard Gaussians and set
 \begin{align*}
   (\sin\phi_i,\cos\phi_i)^\top=\Gamma u_i/\norm{\Gamma u_i}.
 \end{align*}
 \item \emph{Rotate each qubit.} Set
 \begin{align}
   \theta_0&=\pi/4-0.089286,\quad \omega=-6.041538,\quad
   \theta_i=\theta_0+\omega(h_i-0.04),\notag\\
   A_0&=-\cos\theta_0 X+\sin\theta_0 Y.\label{eq:adaptive}
 \end{align}
 The resulting state is
 \begin{align}
  \ket{\psi_C}=
    \of{\bigotimes_i e^{-\ii\phi_i A_{0,i}/2}
                         e^{-\ii(\theta_i-\theta_0)Z_i/2}}
    \of{\prod_{i<j} e^{\ii a_{ij}X_iX_j/2}}\ket{0^n}.\label{eq:circuit}
 \end{align}
\end{enumerate}
\textbf{Output.}
Choose the $\phi_i$ by conditional expectation and return the better
state. Allow a total error of $\epsilon W$ for choosing the angles and
comparing the two energies.
\end{algorithm}

\paragraph{Well-definedness.}
The star constraints and $q_{ij}\le2$ give $B\succeq-8I$, so $B+kI$
is positive definite. \Cref{lem:row} gives
$0\le h_i\le 1/(k+1)$, and hence $1+c_i>0$. Each row is therefore
nonzero before normalization. The common projection correlates the
rotations on different qubits. The energy of a pair will depend on
these rotations only through $\cos(\phi_i-\phi_j)$.

\section{Analysis}\label{sec:analysis}

The better of the two states does at least as well as any weighted
average of their energies. We compare this average with the SDP one
pair at a time. For each pair $ij$, the circuit's expected energy
determines how often a matching must include $ij$ to meet the target.
The challenge is to meet all these requirements with one distribution
on matchings. Its expected weight cannot exceed that of a maximum weight matching.

The key is to use the same two columns of $T$ to analyze both states.
The star constraints in \cref{sec:transform,sec:rows} bound how strongly
other edges compete with $ij$. We use those bounds to construct the
matching distribution in \cref{sec:matching} and to bound the circuit's
energy in \cref{sec:diff,sec:energy,sec:neighbor}. Both estimates depend
only on $q_{ij}$, $T_{ij}$ and the average of $T_{ii}$ and $T_{jj}$.
We compare them by interval arithmetic in \cref{sec:finish}, then sum
over pairs and choose the angles deterministically in \cref{sec:end}.

\subsection{How often does the matching need to use an edge?}\label{sec:comparison}

Let $M=w(M^*)$ and let $E_{ij}=\E\bra{\psi_C}h_{ij}\ket{\psi_C}$,
averaging over the projection. No positive-weight edge joins two
unmatched vertices, since we could add it to $M^*$. Thus every
positive-weight edge outside $M^*$ has an endpoint in a singlet and
energy $1/2$. Each matched edge has energy $2$, so
\begin{align}
 \bra{\psi_M}H_G\ket{\psi_M}=\frac{3M+W}{2}.\label{eq:matchenergy}
\end{align}
Set $\alpha=\ratio+4\epsilon$ to allow for numerical error. Give the
matching weight $\mu=0.134384$ in the analysis. Its baseline contribution
on each pair is $\mu/2$, with an extra $3\mu/2$ if the pair is matched.
The inclusion probability needed to cover the shortfall is therefore
\begin{align}
  \req_{ij}\defeq
  \frac{\big(2\alpha q_{ij}-2(1-\mu)E_{ij}-\mu\big)_+}{3\mu}.
  \label{eq:req}
\end{align}

\begin{proposition}[Reduction to matching probabilities]\label{lem:comparison}
If one random matching $\mathcal M$ satisfies
$\Pr[ij\in\mathcal M]\ge\req_{ij}$ for all pairs, then
\begin{align}
 \max\ofc{\sum_{i<j}w_{ij}E_{ij},\,\frac{3M+W}{2}}
       \ge\alpha\sum_{i<j}w_{ij}q_{ij}.\label{eq:comparison}
\end{align}
\end{proposition}
\begin{proof}
By \eqref{eq:req}, $(1-\mu)E_{ij}+
\tfrac{\mu}{2}(1+3\Pr[ij\in\mathcal M])\ge\alpha q_{ij}$.
Sum using $\E w(\mathcal M)\le M$.
\end{proof}

\subsection{Why the algorithm uses \texorpdfstring{$T$}{T}}\label{sec:transform}

Set $R=B+kI$ and $D_i=\diag(k-4q_{i1},\ldots,k-4q_{in})$. The star
constraint is $S_i=R-D_i-b_ib_i^\top\succeq0$. By Cauchy--Schwarz,
$z=R^{-1}b_i=Te_i$ maximizes $(b_i^\top z)^2/(z^\top Rz)$. Testing
$S_i$ in this direction bounds the whole column.

\begin{lemma}[One column]\label{lem:row}
Let $m_{ij}=C(k-4q_{ij})T_{ij}^2$ for $j\ne i$ and $m_{ii}=0$.
For $g(u)=1-(1-2(k+1)u)^2$, we have
\begin{align}
 \sum_{j\ne i}m_{ij}+C(Te_i)^\top S_iTe_i=g(h_i)\le1.\label{eq:row}
\end{align}
Thus $0\le h_i\le h_*\defeq1/(k+1)$ and $\sum_{j\ne i}v_{ij}\le\gamma$.
\end{lemma}
\begin{proof}
For $z=Te_i$, put $s=b_i^\top z=z^\top Rz=1-kh_i$.
Then $z^\top S_i z+z^\top D_i z=s(1-s)$. Subtract the center term
$kh_i^2$ and multiply by $C$ to get \eqref{eq:row}. Use $S_i\succeq0$
and $0\le v_{ij}\le\gamma m_{ij}$.
\end{proof}

\newpage
\subsection{How strongly do the other edges compete?}\label{sec:rows}

Fix $ij$. The final comparison will depend on just three numbers.
\begin{align*}
 q=q_{ij},\qquad r=-T_{ij},\qquad h=(h_i+h_j)/2.
\end{align*}
Write $\Delta=(h_i-h_j)/2$, $a=k-4q$, $t=2q-1$, $H=4q(2-q)$ and
$m=m_{ij}=Car^2$. The gate is active only for $r>0$. We keep the corresponding part
of $m$ for the matching, writing $m^+_{ij}=Ca(r_+)^2$ and $m^+_{ii}=0$.

For the circuit, consider the gates other than $ij$.
Since $\cos a_{i\ell}=e^{-v_{i\ell}}$, their exponents add when
we multiply their cosines. Define their average total and overlap by
\begin{align}
 x=\frac12\sum_{\ell\ne i,j}(v_{i\ell}+v_{j\ell}),\qquad
 y=\sum_{\ell\ne i,j}\sqrt{v_{i\ell}v_{j\ell}}.\label{eq:xy}
\end{align}
Here $0\le y\le x$. Disjoint neighborhoods give $y=0$ and identical
gate strengths give $y=x$. Indeed $2(x-y)$ is the sum of
$(\sqrt{v_{i\ell}}-\sqrt{v_{j\ell}})^2$ over the same indices.

\paragraph{Testing both endpoints.}
\Cref{lem:row} gives $x\le\gamma(1-m)$ but says nothing about $y$.
Testing the star at $i$ on $T(e_i+\lambda e_j)$ introduces cross terms
that detect common neighbors. The resulting bound is a quadratic
$\mathcal A(\lambda)$ in $\lambda$. For clarity, its coefficients are
\begin{align}
 \mathcal A(\lambda)&=g(h)-m+C\of{2\lambda D+\lambda^2 V
      -\frac{(d_1+\lambda d_2)^2}{H}},\quad A=\mathcal A(0),\label{eq:A}\\
 d_1&=ar-kth,\qquad d_2=1-ah-t(t-kr),\notag\\
 D&=h\big((k+a)r-k(t-kr)\big),\qquad
 V=1-kh-(t-kr)^2-kr^2-ah^2.\notag
\end{align}
At $\lambda=0$ the improvement over $g(h)-m$ is $Cd_1^2/H$.
It comes from projecting onto the coordinate for the pair $ij$.

\begin{lemma}[Two columns]\label{lem:columns}
For $0\le\lambda<1$, define
$\tau_\lambda=(1-\lambda^2)^2/(1+\lambda^2)$ and
$\tau_\lambda^+=(1-\lambda^2)^2/(1+\lambda^2k/f)$. Then
\begin{align}
 \tau_\lambda(x-y)+(1+\lambda)^2y&\le
          Y_\lambda\defeq\gamma\mathcal A(\lambda),\label{eq:overlap}\\
 \tau_\lambda^+\sum_{\ell\ne i,j}
          (m^+_{i\ell}+m^+_{j\ell})/2&\le\mathcal A(\lambda).\label{eq:othermass}
\end{align}
\end{lemma}
\begin{proof}[Proof sketch]
Project $T(e_i+\lambda e_j)$ off $e_j$ in the inner product given
by $S_i$ and average with the analogous inequality at $j$. For an index
$\ell$ where both gates are present, the cross term bounds their
geometric mean. If just one gate is present, minimizing over the other
entry of $T$ gives $\tau_\lambda$. The identical argument without the
cap $f$ in \eqref{eq:gate} gives $\tau_\lambda^+$. See \cref{app:rows}.
\end{proof}

Consequently, with both infima over $0\le\lambda<1$,
\begin{align}
 x\le X\defeq\inf_\lambda\frac{Y_\lambda}{\tau_\lambda},
 \qquad
 \sum_{\ell\ne i,j}(m^+_{i\ell}+m^+_{j\ell})/2
       \le L\defeq\inf_\lambda\frac{\mathcal A(\lambda)}{\tau_\lambda^+}.
 \label{eq:XL}
\end{align}
If $y=x$, the first bound improves to $x\le Y_\lambda/(1+\lambda)^2$
for every $\lambda$. At $\lambda=0$, before discarding signs,
the same test gives $\sum_{\ell\ne i,j}(m_{i\ell}+m_{j\ell})/2\le A$.

\newpage
\subsection{Which matching probabilities can we guarantee?}\label{sec:matching}

We first construct a matching with initial inclusion probabilities
$\pi^0_{ij}$. Then we add some edges when both endpoints are free.
Edmonds' matching polytope theorem~\cite{edmonds1965} says that
nonnegative $\pi^0_{ij}$ are simultaneously realizable exactly when
\begin{align}
 \sum_{j\ne i}\pi^0_{ij}\le1,\qquad
 2\sum_{ij\subset S}\pi^0_{ij}\le |S|-1\quad (|S|\text{ odd}).
 \label{eq:edmonds}
\end{align}
Here $ij\subset S$ denotes an unordered pair contained in $S$.

\paragraph{Large odd sets.}
Define two normalized quantities, with $0/0=0$,
\begin{align}
 \nu_{ij}=\frac{m}{m+A},\qquad
 \nu^+_{ij}=\frac{m^+_{ij}}{m^+_{ij}+L}.\label{eq:normalized}
\end{align}
For every $S$, each sums to at most $|S|/2$ over $ij\subset S$.
To see this, set $W_i^+=\sum_j m^+_{ij}$. By \eqref{eq:XL},
$m^+_{ij}+L\ge (W_i^++W_j^+)/2$. When $m^+_{ij}>0$,
\begin{align*}
 \nu^+_{ij}\le\frac{2m^+_{ij}}{W_i^++W_j^+}
 \le \frac12\of{\frac{m^+_{ij}}{W_i^+}+\frac{m^+_{ij}}{W_j^+}}.
\end{align*}
Each vertex contributes at most $1/2$ to the sum. The same argument
works for $\nu$ since the test at $\lambda=0$ bounds the average
remaining $m$ by $A$ before discarding signs, as shown in \cref{app:rows}.

\paragraph{Why five vertices require a separate bound.}
The condition $\pi^0_{ij}\le(6/7)\nu^+_{ij}$ suffices for odd sets of size
at least seven. On five vertices it allows a total strictly larger than
two. We need a bound whose average over the ten pairs is at most $1/5$.

\begin{lemma}[Five vertices]\label{lem:five}
Let $b=0.055208$ and define
\begin{align}
 L_5&=m-\frac{g(h)}4+
 C\of{2bd_1-b^2(10.24-11.6q)+\frac{(d_1-1.2bq)^2}{32q}},\label{eq:L5}\\
 Q_5&=\frac15+0.510407\of{\nu_{ij}-\frac14}
           +0.037431\of{q-\frac78}+0.174396L_5.\label{eq:Q5}
\end{align}
For every five-element set $S$, $\sum_{ij\subset S}Q_5(ij)\le2$.
\end{lemma}
\begin{proof}[Proof sketch]
Each correction to $1/5$ has nonpositive average. We just bounded the
average of $\nu$ by $1/4$. For $P_S=\sum_{ij\subset S}q_{ij}$ and
$\chi=\one_S$, the star constraints give
\begin{align*}
 0\le\sum_{i\in S}\chi^\top S_i\chi\le28P_S-\frac{16}5 P_S^2.
\end{align*}
Thus $P_S\le35/4$. To get $\sum_{ij\subset S}L_5(ij)\le0$, test each
star on $Te_i-b\chi$. The shift keeps track of how much of column $i$
lies in $S$. Projecting against the other four coordinates gives the
last square in \eqref{eq:L5}. See \cref{app:matching}.
\end{proof}
The specific coefficients in \eqref{eq:Q5} help the final scalar
comparison. Only their nonnegativity matters in this lemma.
\newpage
\begin{lemma}[Simultaneous matching probabilities]\label{lem:matching}
Suppose $Q_5\ge0$ on every pair. Let $\pi^0_{ij}$ be the largest
nonnegative number satisfying the four bounds
\begin{align}
 \pi^0_{ij}&\le m^+_{ij},&
 \pi^0_{ij}&\le\frac67\nu^+_{ij},&
 \pi^0_{ij}&\le Q_5,&
 \pi^0_{ij}&\le\of{\frac13+0.47(q-1)}_+.\label{eq:initial}
\end{align}
There is one random matching whose inclusion probability on each pair
is at least
\begin{align}
 \pi_{ij}=
 \begin{cases}
  \pi^0_{ij},&q\le3/2,\\
  \max\{\pi^0_{ij},1-2L\},&q>3/2 .
 \end{cases}\label{eq:pi}
\end{align}
\end{lemma}
\begin{proof}
Each bound in \eqref{eq:initial} serves one of the constraints in
\eqref{eq:edmonds}. The first gives the degree bound since
$m^+_{ij}\le m_{ij}$. For $s=|S|\ge7$, the second gives
$\sum_{ij\subset S}\pi^0_{ij}\le(6/7)(s/2)\le(s-1)/2$.
The third handles five vertices by \cref{lem:five}. On three vertices,
if any $\pi^0_{ij}$ vanishes, the other two sum to at most one by the
degree bound. Otherwise the positive parts in the last bound can be
removed. Summing and applying $q_{ij}+q_{i\ell}+q_{j\ell}\le3$ gives
$\sum_{ij\subset S}\pi^0_{ij}\le1$.

Now draw a matching with these initial probabilities. Add every pair
with $q>3/2$ whose endpoints are both free. Two such pairs cannot
meet, by \eqref{eq:triangle}. A pair $ij$ with $q>3/2$ can be missing
at the end only if some other pair initially occupied $i$ or $j$.
By the union bound this has probability at most
\begin{align*}
 \sum_{\ell\ne i,j}(\pi^0_{i\ell}+\pi^0_{j\ell})
 \le \sum_{\ell\ne i,j}(m^+_{i\ell}+m^+_{j\ell})\le2L.
\end{align*}
No edge was removed. This proves both lower bounds in \eqref{eq:pi}.
\end{proof}

We now know what the matching can supply, subject to the sign of $Q_5$.
Both $Q_5$ and $\pi_{ij}$ depend only on $q,r,h$. We next bound what the
circuit needs from the matching using these same three numbers.

\subsection{How far apart can the two local angles be?}\label{sec:diff}

The average angle is $\theta=(\theta_i+\theta_j)/2=\theta_0+\omega(h-0.04)$.
Their difference is $2\omega\Delta$. Define
\begin{align}
 D_+=\frac{2q}{k+2q}-h-r,\quad
 D_-=\frac{2-2q}{k+2-2q}-h+r,\quad
 F=4(k+1)^2+\frac{Ck^2t^2}{H}.\label{eq:slacks}
\end{align}
\begin{lemma}[Unequal rotations]\label{lem:slack}
We have $D_\pm\ge0$, $|r|\le1/2$ and
\begin{align}
 \Delta^2\le\min\ofc{h^2,(h_*-h)^2,D_+D_-,(A-x/\gamma)/F}.
 \label{eq:delta}
\end{align}
\end{lemma}
\begin{proof}[Proof sketch]
The first two bounds use $0\le h\pm\Delta\le h_*$. Restricting
$(B+kI)^{-1}$ to $i,j$ and comparing with the inverse of the restriction
gives the third. The last is the term lost when replacing $h_i,h_j$ by
their average in the star test at $\lambda=0$. Thus large $x$ forces
the two angles to be close. See \cref{app:rows}.
\end{proof}

\newpage
\subsection{The circuit energy on one edge}\label{sec:energy}

Write $p_\phi=(1-\cos(\phi_i-\phi_j))/2$. Thus $p_\phi=0$ for aligned
projected directions and $p_\phi=1$ for opposite directions. We first
evaluate the energy in these two cases. In all the products below
$\ell$ ranges over vertices other than $i,j$. Define
\begin{align*}
 P_s&=\prod_\ell\cos a_{s\ell}\quad(s=i,j),&
 C_\pm&=\prod_\ell\cos(a_{i\ell}\pm a_{j\ell}),&
 J&=(C_-+C_+)/2,& K&=(C_--C_+)/2.
\end{align*}

\begin{lemma}[Energy on one edge]\label{lem:energy}
The energy on $ij$ is a nondecreasing affine function of $p_\phi$,
\begin{align}
 \bra{\psi_C}h_{ij}\ket{\psi_C}
   &=\angles(p_\phi)=(1-p_\phi)E_{\parallel}+p_\phi E_{\rm opp},
       \label{eq:energy}\\
 2E_{\parallel}&=1-J-K\cos(2\omega\Delta)
           +\sin a_{ij}(P_i-P_j)\sin(2\omega\Delta),\notag\\
 2E_{\rm opp}&=1+J+K\cos(2\theta)
           +\sin a_{ij}(P_i+P_j)\sin(2\theta).\notag
\end{align}
We have $e^{-\gamma}\le P_i,P_j\le1$ and
\begin{align}
 J\ge P_iP_j=e^{-2x},\qquad K\ge0,\qquad J+K=C_-\le1.\label{eq:JK}
\end{align}
All pair energies can be evaluated in $O(n^3)$ arithmetic operations.
\end{lemma}
\begin{proof}[Proof sketch]
Before the single-qubit rotations, the $ZZ$ and $YY$ correlations
are $J$ and $K$. Each other qubit measured in the $X$ basis contributes
one uniform sign shared by its gates to $i$ and $j$. Averaging over these
signs gives the two cosine products. The direct gate supplies the $XY$
and $YX$ correlations $P_j\sin a_{ij}$ and $P_i\sin a_{ij}$.
The last two rotations give a factor $\cos(\phi_i-\phi_j)$ for axes
perpendicular to $A_0$. See \cref{app:energy}.
\end{proof}

With no competing gates, $J=P_i=P_j=1$ and $K=0$, giving
$\angles(p)=p(1+\sin a_{ij}\sin(2\theta))$. In general, $P_i,P_j$
attenuate this direct gain and $K$ can lower the energy when the
projected directions are close. We treat the projection first.

\begin{lemma}[Mean separation]\label{lem:projection}
Let $d(u)=k+c(u)^2-(k-c(u))^2u$. The squared norm of row $i$ before
normalization is $d(h_i)/k>0$. Put
\begin{align}
 \upsilon=-u_i\cdot u_j
    =\frac{kt-(k-c(h+\Delta))(k-c(h-\Delta))r}
            {\sqrt{d(h+\Delta)d(h-\Delta)}}.\label{eq:correlation}
\end{align}
Then $E_{ij}=\angles(\bar p)$, where
\begin{align}
 \bar p=\E p_\phi=\mathcal P(\upsilon),\quad
 \mathcal P(v)=\frac{1+\sum_{a\ge0}b_a v^{2a+1}}2,\quad
 b_0=\frac\pi4,\quad
 \frac{b_{a+1}}{b_a}=\frac{(2a+1)^2}{4(a+1)(a+2)}.\label{eq:kernel}
\end{align}
The $b_a$ are positive and sum to one, so $\mathcal P$ is increasing.
\end{lemma}
\begin{proof}[Proof sketch]
Expand the row Gram matrix using $(B+kI)^{-1}=(I-T)/k$.
The planar Gaussians $\Gamma u_i$ and $-\Gamma u_j$ have cross-covariance
$\upsilon I$. Integrating their normalized inner product gives the
series in \eqref{eq:kernel}~\cite{briet2010}. \Cref{app:projection}
derives the series and uses \eqref{eq:delta} to bound $\bar p$ from below.
\end{proof}

\newpage
\subsection{Why common neighbors matter}\label{sec:neighbor}

Suppose $x$ is fixed. If no vertex receives gates from both endpoints,
then $K=0$. If the gate strengths at the endpoints agree, the entire
overlap $y=x$ might come from a single vertex. This gives
$K=1-e^{-2x}$. Splitting the overlap equally between two vertices gives
$K=2e^{-x}(1-e^{-x})$, smaller by $(1-e^{-x})^2$. Thus it helps to bound
both the total overlap and the contribution from any one vertex.

\begin{lemma}[Total overlap]\label{lem:overlap}
The products in \cref{lem:energy} satisfy
\begin{align}
 K\le1-e^{-2y},\qquad J+K\le e^{-2(1-\gamma/4)^2(x-y)}.\label{eq:cosbounds}
\end{align}
If $s_\ell=\tan a_{i\ell}\tan a_{j\ell}\le\sigma<1$ for all $\ell\ne i,j$,
then
\begin{align}
 J^2-K^2\ge e^{-4x}-\sigma e^{-2x}K.\label{eq:product}
\end{align}
\end{lemma}
\begin{proof}[Proof sketch]
One neighbor contributes at most $1-e^{-2\sqrt{v_{i\ell}v_{j\ell}}}$
to its own $K$ term. Combining neighbors gives the first inequality
by induction. For the second use $\cos t\le e^{-t^2/2}$ in $C_-$
and compare each angle difference with the difference of the two
square roots of the gate costs. \Cref{app:energy} proves both bounds.

For the last inequality, factor out the cosines to get
$J\pm K=e^{-2x}\prod_\ell(1\pm s_\ell)$. Thus
$K\ge e^{-2x}\sum_\ell s_\ell$ and
\begin{align*}
 J^2-K^2=e^{-4x}\prod_\ell(1-s_\ell^2)
 \ge e^{-4x}\big(1-\sigma\textstyle\sum_\ell s_\ell\big)
 \ge e^{-4x}-\sigma e^{-2x}K .
\end{align*}
\end{proof}

\paragraph{How to bound a single contribution.}
At $\ell$, \cref{lem:row} implies $v_{i\ell}+v_{j\ell}\le\gamma$.
This gives $s_\ell\le e^\gamma-1$. We can do better when $x$ is
close to its upper bound $\gamma A$. In this case the star constraints
at the endpoints have little room left after accounting for the gates.

\begin{lemma}[One common neighbor]\label{lem:neighbor}
Define
\begin{align}
 D_*^2=\min\ofc{3q(2-q),\frac{(k+2q)^2(k+1)}{2k}D_+},
 \qquad a_*=k-6+2q-2D_*.\label{eq:diff}
\end{align}
For every $\ell\ne i,j$ we have $|q_{i\ell}-q_{j\ell}|\le D_*$.
If $a_*>f$, then $x\le\gamma f A/a_*$. Moreover
\begin{align}
 s_\ell\le\sigma(x)\defeq
 \min\ofc{e^\gamma-1,\ \of{\sigma_0+\sigma_1\sqrt{A-x/\gamma}}^2}<1 ,
 \label{eq:sigma}
\end{align}
where $\sigma_0,\sigma_1$ are nonnegative functions of $q,r,h$ given explicitly
in \eqref{eq:localconstants} in \cref{app:neighbor}.
\end{lemma}
\begin{proof}[Proof sketch]
Use the quadratic triangle constraint and Cauchy--Schwarz in
$(B+kI)^{-1}$ to get the two bounds defining $D_*$. The linear
triangle constraint now forces both $k-4q_{i\ell}$ and $k-4q_{j\ell}$
to be at least $a_*$. This accounts for the improvement when the
cap $f$ is active. Testing the remaining part of each star against
$e_\ell$ bounds the geometric mean of the two gate costs by a square
of an affine function of $\sqrt{A-x/\gamma}$. Translate to tangents
using $\tan a_{i\ell}=\sqrt{e^{2v_{i\ell}}-1}$. See \cref{app:neighbor}.
\end{proof}
\newpage
\subsection{The scalar comparison}\label{sec:finish}

We can now compare the circuit and the matching without knowing the
graph. Fix $q,r,h$ with
\begin{align*}
 0<q<2,\quad |r|\le1/2,\quad 0\le h\le h_*,\quad
 D_\pm\ge0,\quad \mathcal A(\lambda)\ge0\quad(0\le\lambda<1).
\end{align*}
These three numbers determine the direct gate by \eqref{eq:gate}, the
mean angle $\theta$, and all the expressions defining $\pi_{ij}$.
Here and below we use the minimum of the four upper bounds in
\eqref{eq:initial} as a scalar formula even before checking $Q_5\ge0$.

\paragraph{Fix the total strength $x$ of the other gates.}
Take $0\le x\le X$, also imposing $x\le\gamma f A/a_*$ if $a_*>f$.
The two-column test bounds the overlap by
\begin{align}
 y\le y_+(x)\defeq\min\ofc{x,\inf_{0<\lambda<1}
     \frac{Y_\lambda-\tau_\lambda x}{(1+\lambda)^2-\tau_\lambda}}.
 \label{eq:ymax}
\end{align}
In particular we can eliminate $y$ by replacing it by $y_+(x)$ in
\eqref{eq:cosbounds}, since both right sides increase with $y$.
Let $\mathcal V(q,r,h)$ be the infimum of $\angles(\bar p)$ over such
$x$ and the following choices.
\begin{enumerate}[leftmargin=*,itemsep=2pt,topsep=4pt]
 \item Choose $\Delta$ satisfying \eqref{eq:delta}. Compute $\upsilon$
 and $\bar p$ by \eqref{eq:correlation} and \eqref{eq:kernel}, requiring
 $|\upsilon|\le1$.
 \item Choose $e^{-\gamma}\le P_i,P_j\le1$ with $P_iP_j=e^{-2x}$.
 \item Choose $J,K$ satisfying \eqref{eq:JK}, \eqref{eq:cosbounds}
 with $y=y_+(x)$, and \eqref{eq:product} with $\sigma=\sigma(x)$.
\end{enumerate}
Omit choices with $y_+(x)<0$ and triples with no feasible choice.
Every actual edge satisfies these conditions by
\cref{lem:columns,lem:slack,lem:energy,lem:projection,lem:overlap,lem:neighbor}.
Thus $E_{ij}\ge\mathcal V(q,r,h)$.

\begin{lemma}[Scalar comparison, computer-assisted]\label{lem:certificate}
For every remaining triple, with $\alpha$ and $\mu$ as in \cref{sec:comparison},
\begin{align}
 Q_5\ge0,\qquad
 (1-\mu)\mathcal V(q,r,h)+\frac{\mu}{2}(1+3\pi_{ij})\ge\alpha q.
 \label{eq:scalar}
\end{align}
\end{lemma}
\begin{proof}[Proof sketch]
For fixed $x$, bound $|\Delta|$ by \eqref{eq:delta} and use monotonicity
to replace $\bar p$ by a lower bound. The product $P_iP_j$ is fixed.
Writing $P_i,P_j$ as $e^{-x\pm u}$ with $|u|\le\gamma/2$ bounds their
sum and difference. It remains to bound an affine function of $J,K$.

Set $Z=e^{-2x}$ and $c_+=e^{-2(1-\gamma/4)^2(x-y_+(x))}$. Then
\begin{align*}
 \max\ofc{Z,\sqrt{Z^2+K^2-\sigma(x)ZK}}
     \le J\le c_+-K,\qquad 0\le K\le1-e^{-2y_+(x)}.
\end{align*}
For a negative coefficient of $J$ use the upper bound. Otherwise a
supporting line to the square root gives a lower bound. In either case
the resulting affine function of $K$ is minimized at an endpoint.
\Cref{app:energy,app:neighbor} give the bounds on intervals of $x$.

It remains to check boxes of $(q,r,h)$. On each box the verifier
rounds outward to bound $Q_5$ and $\pi_{ij}$ from below and $q$ from
above. For the circuit it first tries the entire range of $x$, then
smaller intervals if needed. A box passes if it is infeasible or if
these bounds imply both inequalities in \eqref{eq:scalar}. Otherwise
the verifier bisects each of the three sides and repeats the test on
the eight smaller boxes. All $47{,}709{,}944$ boxes visited are resolved
this way. \Cref{app:check} gives the interval proof.
\end{proof}

\newpage
\subsection{Putting the bounds together}\label{sec:end}

\paragraph{One matching distribution suffices.}
The first inequality of \cref{lem:certificate} holds on every pair,
including nonedges. Hence \cref{lem:matching} supplies a single random
matching $\mathcal M$ with inclusion probabilities at least $\pi_{ij}$.
The second inequality and $E_{ij}\ge\mathcal V(q,r,h)$ give
\begin{align*}
 3\mu\,\pi_{ij}
 \ge\big(2\alpha q_{ij}-2(1-\mu)E_{ij}-\mu\big)_+.
\end{align*}
This is exactly $\pi_{ij}\ge\req_{ij}$. The edgewise argument is now
complete. By \cref{lem:comparison}, the better of the mean circuit
energy and the maximum weight matching state achieves the target for
the given SDP solution. The algorithm never has to find $\mathcal M$.

\begin{lemma}[Deterministic choice of angles]\label{lem:det}
For every $\epsilon>0$, given a feasible SDP solution as above, we can
choose the angles $\phi_i$ deterministically to obtain circuit energy
at least $\sum_{i<j}w_{ij}E_{ij}-\epsilon W$ in time polynomial in the
input size and $1/\epsilon$.
\end{lemma}
\begin{proof}[Proof sketch]
By \cref{lem:energy}, the energy is affine in each projected unit vector
when the others are fixed. Fix the entries of $\Gamma$ successively by
conditional expectation. For each pair, the two projected vectors before
normalization have just four Gaussian coordinates, so we can evaluate
each conditional mean by a grid in fixed dimension. To handle projections
near zero, smooth the normalization, obtaining vectors in the unit disk.
A disk vector is a convex combination of two opposite unit vectors. Choose their signs
by conditional expectation to recover unit vectors. \Cref{app:implementation}
bounds the errors and running time.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Assume $W>0$. Take $\epsilon=10^{-6}$ in \cref{alg}. The computed SDP
solution has value at least $\sdp(G)-\epsilon W$. Use \cref{lem:det}
with sufficient accuracy that choosing the angles and comparing the
two candidates together cost at most $\epsilon W$. Writing $\alg(G)$
for the energy of the returned state, we obtain
\begin{align*}
 \alg(G)
 &\ge \max\ofc{\sum_{i<j}w_{ij}E_{ij},\,\frac{3M+W}{2}}-\epsilon W \\
 &\ge \alpha\sum_{i<j}w_{ij}q_{ij}-\epsilon W
     &&\text{by \cref{lem:comparison}}\\
 &\ge \alpha\,\sdp(G)-(1+\alpha)\epsilon W\\
 &\ge \big(\alpha-2(1+\alpha)\epsilon\big)\sdp(G).
\end{align*}
The last step uses $\sdp(G)\ge W/2$, witnessed by the maximally
mixed state. Since $\alpha\le1$, the two errors cost at most
$4\epsilon$ in the approximation ratio. Thus
\begin{align*}
 \alg(G)\ge(\alpha-4\epsilon)\sdp(G)
   =\ratio\,\sdp(G)\ge\ratio\,\proj(G)\ge\ratio\,\opt(G),
\end{align*}
where the last two inequalities follow from \cref{lem:sdp}.

The SDP, maximum weight matching, angle selection and energy comparison
take polynomial time by \cref{lem:energy,lem:det} and
\cref{app:implementation}. The interval calculation proves a fixed
inequality and is independent of the input graph.
\end{proof}

\clearpage 
\section*{Acknowledgements}
E.L. is supported by a KIAS Individual Grant CG093802 at Korea Institute for Advanced Study.
O.P. acknowledges that this material is based upon work supported by the U.S. Department of Energy, Office of Science, Accelerated Research in Quantum Computing, Fundamental Algorithmic Research toward Quantum Utility (FAR-Qu). 
J.S. acknowledges that this material is based upon work supported by the National Science Foundation Graduate Research Fellowship under Grant No.\ 2140001. 
J.S. acknowledges that this work is funded in part by the STAQ project under award NSF Phy-232580; in part by the US Department of Energy Office of Advanced Scientific Computing Research, Accelerated Research for Quantum Computing Program.

This article has been authored by an employee of National Technology \& Engineering Solutions of Sandia, LLC under Contract No.\ DE-NA0003525 with the U.S. Department of Energy (DOE). The employee owns all right, title and interest in and to the article and is solely responsible for its contents. The United States Government retains and the publisher, by accepting the article for publication, acknowledges that the United States Government retains a non-exclusive, paid-up, irrevocable, world-wide license to publish or reproduce the published form of this article or allow others to do so, for United States Government purposes. The DOE will provide public access to these results of federally sponsored research in accordance with the DOE Public Access Plan \url{https://www.energy.gov/downloads/doe-public-access-plan}.

\clearpage
\pdfbookmark[1]{References}{references}
\printbibliography
\appendix
\normalsize
\Needspace{12\baselineskip}
\section{Testing a star with two columns of \texorpdfstring{$T$}{T}}\label[appendix]{app:rows}

We use the notation of \cref{sec:rows}. First we record the matrix
inequality behind $D_+$ and $D_-$ in \eqref{eq:slacks}.
Compress $I-T=k(B+kI)^{-1}$ to the span of $(e_i-e_j)/\sqrt2$
and $(e_i+e_j)/\sqrt2$. The compression of the inverse of a positive
definite matrix dominates the inverse of the compression, by the
Schur complement. The compression of $B+kI$ is diagonal with entries
$k+2q$ and $k+2-2q$. Therefore
\begin{align*}
    \begin{pmatrix}D_+&-\Delta\\-\Delta&D_-\end{pmatrix}\succeq0.
\end{align*}
This gives $D_\pm\ge0$ and $\Delta^2\le D_+D_-$. Since $h\ge0$, the
two diagonal inequalities give $-2/(k+2)\le r\le4/(k+4)$.
In particular $|r|\le1/2$, and $r<0$ implies $q<1$.

\begin{proof}[Proof of \cref{lem:columns}]
Write $\xi_\ell=-T_{i\ell}$, $\eta_\ell=-T_{j\ell}$,
$\rho_\ell=k-4q_{i\ell}$ and $\delta_\ell=k-4q_{j\ell}$ for
$\ell\ne i,j$. Put $u=T(e_i+\lambda e_j)$. Since $e_j^\top S_i e_j=H$, we can
subtract the projection onto $e_j$ in the inner product given by $S_i$.
This gives $u^\top S_i u\ge(e_j^\top S_i u)^2/H$, where
\begin{align*}
    e_j^\top S_i u=ar-kth_i+\lambda\of{1-ah_j-t(t-kr)}.
\end{align*}
Using $BT=B-kT$ and $TBT=B-kT-kT^2$ to expand the left side gives
\begin{align*}
    \sum_{\ell\ne i,j}\rho_\ell(\xi_\ell+\lambda\eta_\ell)^2
      &\le kh_i-k(k+1)h_i^2-ar^2-\frac{(e_j^\top S_i u)^2}{H}\\
      &\quad+2\lambda\ofb{-kh_i(t-kr)+kh_i r+ah_jr}\\
      &\quad+\lambda^2\ofb{1-kh_j-(t-kr)^2-kr^2-ah_j^2}.
\end{align*}
The right side is concave in $(h_i,h_j)$ since $a>0$. Average with
the bound obtained by interchanging $i,j$, replace both diagonals on
the right by their mean, and multiply by $C$. Using \eqref{eq:A}, we get
\begin{align}
 \frac C2\sum_{\ell\ne i,j}
  \ofb{\rho_\ell(\xi_\ell+\lambda\eta_\ell)^2+
       \delta_\ell(\eta_\ell+\lambda\xi_\ell)^2}
 \le \mathcal A(\lambda).\label{eq:columns}
\end{align}
In particular, $\lambda=0$ bounds the average of the remaining row
sums of $m$ by $A$.

For \eqref{eq:overlap} let $f=k-4$ and $0\le\lambda<1$.
Fix a neighbor $\ell$ and omit this subscript for the next two paragraphs. If $\xi,\eta\ge0$, expand the two squares
in \eqref{eq:columns} and multiply by $\gamma$. The constant term
bounds this neighbor's contribution to $x$. By AM--GM,
$\rho+\delta\ge2\sqrt{\rho\delta}$ and
$\rho\eta^2+\delta\xi^2\ge2\sqrt{\rho\delta}\,\xi\eta$.
The other two terms thus bound its contribution to $(2\lambda+\lambda^2)y$.
Indeed $x+(2\lambda+\lambda^2)y=(x-y)+(1+\lambda)^2y$ and
$\tau_\lambda\le1$. These bounds apply term by term.

If $\xi>0>\eta$, then $q_{j\ell}<1$ by \eqref{eq:slacks} for $j\ell$,
so $\delta\ge f$. Minimizing over $\eta$ gives
\begin{align*}
    \rho(\xi+\lambda\eta)^2+\delta(\eta+\lambda\xi)^2
    \ge\frac{\rho(1-\lambda^2)^2}{1+\lambda^2\rho/\delta}\xi^2
    \ge \tau_\lambda\min\{\rho,f\}\xi^2.
\end{align*}
For the last step replace $\rho$ by $\min\{\rho,f\}$ and $\delta$ by
$f$ using monotonicity, then bound the new denominator by $1+\lambda^2$. The opposite
case is symmetric, and two nonpositive entries give zero gate strength.

To prove \eqref{eq:othermass} use $m^+$ in place of $v$, eliminating
the factor $\gamma$. In the opposite-sign case we no longer cap
$\rho_\ell$, so use $\rho_\ell/\delta_\ell\le k/f$ in the denominator.
This gives $\tau_\lambda^+$, and we can discard the nonnegative
overlap term. Taking infima yields \eqref{eq:XL}.
\end{proof}

\begin{proof}[Proof of \cref{lem:slack}]
At $\lambda=0$ we can keep the squared norm after the projection.
Put $z_i=Te_i-(ar-kth_i)e_j/H$ and
$\varepsilon_i=Cz_i^\top S_i z_i$, and interchange $i,j$ to define
$z_j,\varepsilon_j$. We have
\begin{align*}
   \varepsilon_i
   &= C(Te_i)^\top S_i Te_i-C\frac{(e_j^\top S_i Te_i)^2}{H}\\
   &= g(h_i)-\sum_\ell m_{i\ell}-C\frac{(ar-kth_i)^2}{H}.
\end{align*}
Averaging with the corresponding identity at $j$ replaces $g(h_i)$
by $g(h)-4(k+1)^2\Delta^2$ and the numerator $(ar-kth_i)^2$ by
$d_1^2+k^2t^2\Delta^2$. Consequently,
\begin{align}
 \frac{\varepsilon_i+\varepsilon_j}2+F\Delta^2
 = A-\frac12\sum_{\ell\ne i,j}(m_{i\ell}+m_{j\ell})
 \le A-x/\gamma,\label{eq:residual}
\end{align}
where the inequality uses
$v_{i\ell}\le\gamma m_{i\ell}$. Nonnegativity of $\varepsilon_i$
and $\varepsilon_j$ gives the last bound in \eqref{eq:delta}.
The first two use $h\pm\Delta\in[0,h_*]$ and the third was proved
at the start of this appendix.
\end{proof}

\section{The inequality on five vertices}\label[appendix]{app:matching}

\begin{proof}[Proof of \cref{lem:five}]
Write $P_S=\sum_{ij\subset S}q_{ij}$, $s_i=\sum_{j\in S}q_{ij}$,
$E_i=2s_i-6.4$ and $\chi=\mathbf1_S$. Expanding \eqref{eq:star},
\begin{align}
    0\le\sum_{i\in S}\chi^\top S_i\chi
      =28P_S-4\sum_{i\in S}s_i^2
      \le28P_S-\frac{16}5 P_S^2.\label{eq:qsum}
\end{align}
Thus $P_S\le35/4$ and the average $q$ on the ten pairs is at most $7/8$.
We already bounded the average $\nu_{ij}$ by $1/4$. It remains to show
that the sum of $L_5$ is nonpositive.

Let $w_i=Te_i-b\chi$ and $\zeta_i=w_i^\top S_i w_i$.
For this calculation write $G_{ij}=10.24-11.6q$ and $U_{ij}=d_1-1.2bq$.
The right side of the equality in \eqref{eq:qsum} is
$2\sum_{ij\subset S}G_{ij}-\sum_{i\in S}E_i^2$.
Moreover $(S_i Te_i)_j=ar-kth_i$, whose average with the expression
at $j$ is $d_1$. Expanding the shifted forms and using \eqref{eq:row}
gives
\begin{align}
    \sum_{i\in S}(\zeta_i+b^2 E_i^2)
     &\le \frac2C\sum_{ij\subset S}
       \ofb{\frac{g(h)}4-m-C(2bd_1-b^2G_{ij})}.
       \label{eq:shift}
\end{align}
Here we dropped the terms on pairs leaving $S$ and used
$g(h_i)+g(h_j)\le2g(h)$, counting each vertex four times.

To recover the square in \eqref{eq:L5}, observe that
$(S_i\chi)_j=14q-2s_j-2ts_i$. Consequently
\begin{align*}
    \frac{(S_i w_i)_j+(S_j w_j)_i}{2}=U_{ij}+bq(E_i+E_j).
\end{align*}
The square of the left side is at most $H(\zeta_i+\zeta_j)/2$ by
Cauchy--Schwarz. Applying Cauchy--Schwarz once more and using
$H+4q^2=8q$ yields
\begin{align*}
    U_{ij}^2\le8q\of{\frac{\zeta_i+\zeta_j}2+
                           b^2\frac{E_i^2+E_j^2}2}.
\end{align*}
Divide by $16q$ and sum over the ten pairs. The right side sums to
the left side of \eqref{eq:shift}. Substitution gives
$\sum_{ij\subset S}L_5(ij)\le0$, as desired.
\end{proof}

\section{The planar projection}\label[appendix]{app:projection}

\begin{proof}[Proof of \cref{lem:projection}]
Let $b_c=0.360183$ be the slope of $c$. We will also derive a lower
bound $p$ on $\bar p$ depending only on $q,r,h$ for the interval check.
The Gram matrix before row normalization is
$(B+\diag(c_i))(B+kI)^{-1}(B+\diag(c_i))$.
Writing $B+\diag(c_i)=(B+kI)-\diag(k-c_i)$ shows that its $i$th
diagonal entry is $d(h_i)/k$. Its $ij$ entry multiplied by $-k$ is
\begin{align*}
    kt-(k-c_i)(k-c_j)r
      =kt-(k-c(h))^2r+b_c^2 r\Delta^2
      \ \ge\ N\defeq kt-(k-c(h))^2r+b_c^2\min\{0,r\}h^2.
\end{align*}

We need both an upper and a lower bound on the normalizing denominator
since $N$ may be negative. Let $z^2=\min\{h^2,(h_*-h)^2,D_+D_-\}$.
Then $|\Delta|\le z$ by \eqref{eq:delta}. We have
\begin{align}
    d_-&\le\sqrt{d(h_i)d(h_j)}\le d(h),\label{eq:den}\\
    d_-&\defeq\max\ofc{
       d(0)-2\sqrt{d(0)}\of{\sqrt{d(0)}-\sqrt{d(h_*)}}\frac h{h_*},
       \sqrt{\of{d(h)^2-d'(h)^2z^2}_+}}.\notag
\end{align}
Differentiating gives
\begin{align*}
    d'(u)&=2b_c c(u)-(k-c(u))^2+2b_c(k-c(u))u,\\
    d''(u)&=2b_c^2(1-u)+4b_c(k-c(u)).
\end{align*}
On $[0,h_*]$, $1.48<c(u)<1.53$ gives $5<d<13$, $d'<-55$ and
$0<d''<13$. Hence $d$ is convex and $\sqrt d$ is concave since
$2dd''<(d')^2$. This proves the upper bound by concavity of $\sqrt d$ and AM--GM. For the first
lower bound multiply the two chord bounds on $\sqrt d$ and drop the
nonnegative quadratic term. The result is positive since $2\sqrt5>\sqrt{13}$.
For the second use the tangent to $d$ at $h$ at both endpoints.
If either tangent value is negative the second bound is zero.

Thus $\upsilon\ge u$ in \eqref{eq:correlation}, where $u=N/d(h)$ for $N\ge0$ and
$u=\max\{-1,N/d_-\}$ otherwise. In particular $N\le d(h)$.
We next prove
\eqref{eq:kernel}, which in turn gives $\bar p\ge p\defeq\mathcal P(u)$.

Let $U,V$ be standard planar Gaussians with
cross-covariance $vI$. Their expected normalized dot product is the
odd series $2\mathcal P(v)-1$ of \eqref{eq:kernel}. Indeed, write
$1/\norm U=(1/\sqrt\pi)\int_0^\infty \frac1{\sqrt{s}}e^{-s\norm U^2}\,ds$
and likewise for $V$. Completing the square gives
\begin{align*}
    \E\ofb{(U\cdot V)e^{-s\norm U^2-t\norm V^2}}
    =\frac{2v}{\of{(1+2s)(1+2t)-4v^2st}^2}.
\end{align*}
We may exchange the integral and expectation since the absolute integral
has mean $\E[|U\cdot V|/(\norm U\norm V)]\le1$.
Expand $(1-z)^{-2}=\sum_{a\ge0}(a+1)z^a$ after factoring out
$(1+2s)^2(1+2t)^2$ from the denominator. The substitutions
$2s/(1+2s)$ and $2t/(1+2t)$ give
$b_a=(a+1)\operatorname{B}(a+1/2,3/2)^2/\pi$, where
$\operatorname{B}$ is the beta function. This gives the stated recurrence.
The coefficients are positive and sum to one by letting $v$ increase to
one. Thus the series is increasing on $[-1,1]$, with endpoint values
given by continuity. Apply it to $U=\Gamma u_i$, $V=-\Gamma u_j$.
Since $2p_\phi-1$ is their normalized dot product, this proves
\eqref{eq:kernel}.
\end{proof}

\section{Energy of the circuit}\label[appendix]{app:energy}

\subsection{The exact expression}

\begin{proof}[Proof of \cref{lem:energy}]
Before the single-qubit rotations, the only possibly nonzero two-qubit
Pauli correlations on $ij$ are
\begin{align*}
    \langle Z_iZ_j\rangle=J,\quad \langle Y_iY_j\rangle=K,\quad
    \langle X_iY_j\rangle=P_j\sin a_{ij},\quad
    \langle Y_iX_j\rangle=P_i\sin a_{ij}.
\end{align*}
Indeed the gates disjoint from $ij$ cancel. Conditioning on measurements
of all other qubits in the $X$ basis leaves independent uniform signs
$\epsilon_\ell$. Apart from the direct gate, the two endpoints see
rotations with angles $\sum_\ell\epsilon_\ell a_{i\ell}$ and
$\sum_\ell\epsilon_\ell a_{j\ell}$. Taking expectations of the products
of cosines and of sines gives $J$ and $K$. The direct gate commutes with
$Z_iZ_j$ and $Y_iY_j$, and conjugating $X_iY_j$ by it gives
$X_iY_j\cos a_{ij}+Z_j\sin a_{ij}$ in the Heisenberg picture.
The other mixed term follows by symmetry. The $XX$ correlation stays zero
and terms with a single $Z$ vanish by parity.

Put $\theta=(\theta_i+\theta_j)/2$ and
$B_0=\sin\theta_0 X+\cos\theta_0 Y$. The rotation about $Z$ maps
the axes $X,Y$ at $i$ to $-\cos\theta_i A_0+\sin\theta_i B_0$
and $\sin\theta_i A_0+\cos\theta_i B_0$. The last rotation fixes
$A_0$. The two images of $B_0$ have dot product $1-2p_\phi$, as do
the two images of $Z$. In particular, the energy is affine in $p_\phi$. Taking the
dot products at $p_\phi=0,1$ gives the two expressions in \eqref{eq:energy}.
Each product takes $O(n)$ operations. The bounds on $P_i,P_j$ follow
from \cref{lem:row} and $P_iP_j=e^{-2x}$ by \eqref{eq:gate}.
Expanding $C_\pm$ by the addition formulas leaves the even terms in $J$
and the odd terms in $K$, all nonnegative. This proves \eqref{eq:JK}.

Subtracting the two endpoint energies gives the slope
\begin{align*}
 E_{\rm opp}-E_{\parallel}
 =J+K\cos\theta_i\cos\theta_j+
 \sin a_{ij}(P_i\cos\theta_i\sin\theta_j+P_j\sin\theta_i\cos\theta_j).
\end{align*}
Every term is nonnegative because $0<\theta_i,\theta_j<\pi/2$ by
\eqref{eq:adaptive} and \cref{lem:row}. This proves monotonicity.
\end{proof}

\subsection{Unequal rotations}

We now derive bounds on $\mathcal E(\bar p)$ that apply throughout
the scalar minimization in \cref{sec:finish}. We write $E_{ij}$ for
this expression even for scalar data that need not come from a circuit.
By monotonicity we may replace $\bar p$ by any lower bound $p\ge0$. With $\beta=\sin^2\theta$,
expanding \eqref{eq:energy} gives
\begin{align*}
 \angles(p)
   &=\tfrac12+(p-\tfrac12)J+
      \tfrac12\big[p\cos(2\theta)-(1-p)\cos(2\omega\Delta)\big]K\\
   &\quad+\frac{\sin a_{ij}}2\big[(P_i+P_j)p\sin(2\theta)
                    +(P_i-P_j)(1-p)\sin(2\omega\Delta)\big].
\end{align*}
The coefficient of $K$ is at least $(1-\beta)p-1/2$.

For any $z\ge|\Delta|$ put $P=p\sin(2\theta)$ and
$Q=2(1-p)|\omega|z$. The last line above contributes
at least $R_0(z)e^{-x}$ in expectation, where
\begin{align}
    R_0(z)=\sin a_{ij}
    \begin{cases}
       \max\{P-Q\sinh(\gamma/2),\sqrt{P^2-Q^2}\},&P\ge Q,\\
       P-Q\sinh(\gamma/2),&P<Q .
    \end{cases}\label{eq:direct}
\end{align}
To see this, let $u=\tfrac12|\log(P_i/P_j)|\le\gamma/2$.
Then $P_i+P_j=2e^{-x}\cosh u$ and $|P_i-P_j|=2e^{-x}\sinh u$.
Use $|\sin(2\omega\Delta)|\le2|\omega|z$. After factoring out
$e^{-x}\sin a_{ij}$ the remaining term is at least
$P\cosh u-Q\sinh u\ge P-Q\sinh(\gamma/2)$. For $P\ge Q$ it is also
at least $\sqrt{P^2-Q^2}$, since it is nonnegative and its square
equals $P^2-Q^2+(P\sinh u-Q\cosh u)^2$.

Initially take $z$ from \eqref{eq:delta} with $x$ replaced by zero.
Let $R=(R_0(z))_+$ and $R_{\rm loss}=(-R_0(z))_+$. As $e^{-x}\le1$,
\begin{align}
    E_{ij}\ge \tfrac12+\of{p-\tfrac12}J+
    \of{(1-\beta)p-\tfrac12}K+R e^{-x}-R_{\rm loss}.
    \label{eq:lower}
\end{align}
A lower bound on $x$ can decrease $z$ in \eqref{eq:delta}. We can
then increase $R$ while retaining the initial $R_{\rm loss}$.

\subsection{Two ways of using the common-neighbor terms}

For any upper bound $X$ on $x$, let $Z=e^{-2X}$. Minimizing the affine part of
\eqref{eq:lower} on $Z\le J\le1$, $0\le K\le1-J$ gives
\begin{align}
    E_{ij}\ge R e^{-X}-R_{\rm loss}
       +\min\ofc{\tfrac12+\of{p-\tfrac12}Z,\ p(1-\beta+\beta Z)}.
       \label{eq:basic}
\end{align}
The value $p$ at the third corner is no smaller than the second term
in the minimum. For a more precise bound put
\begin{align*}
    d_p=(p-\tfrac12)_+,\qquad G=\min\{\beta p,(\tfrac12-(1-\beta)p)_+\}.
\end{align*}
When $p<1/2$ use $J\le1-K$ in \eqref{eq:lower}. Otherwise discard
any positive coefficient of $K$. Both cases give
\begin{align}
    E_{ij}\ge\min\{p,\tfrac12\}+R e^{-X}-R_{\rm loss}+d_pJ-GK.
    \label{eq:refined}
\end{align}

\subsection{Bounds from the overlap}

\begin{proof}[Proof of \cref{lem:overlap}]
We prove the two inequalities in \eqref{eq:cosbounds}. The product
inequality \eqref{eq:product} was proved in \cref{sec:neighbor}.
For the first bound, one neighbor with costs $v_i=v_{i\ell}$ and
$v_j=v_{j\ell}$ contributes
\begin{align*}
    K_\ell=\sqrt{(1-e^{-2v_i})(1-e^{-2v_j})}
        \le1-e^{-2\sqrt{v_iv_j}}
\end{align*}
by concavity of $s\mapsto\log(1-e^{-2e^s})$, with zero costs handled
by continuity. Combining disjoint sets of neighbors gives
$K_{12}=J_1K_2+K_1J_2\le1-(1-K_1)(1-K_2)$ by \eqref{eq:JK}.
Induction proves the claim.

For the second bound, put $a(w)=\arccos(e^{-w^2})$.
For $0\le w\le\sqrt\gamma$,
\begin{align*}
    a'(w)=\frac{2w}{\sqrt{e^{2w^2}-1}}\ge\sqrt2(1-w^2/2),
\end{align*}
using the right derivative at zero. This follows from
$e^{2v}\le((1+v/2)/(1-v/2))^2$ for $v=w^2$, since
$\operatorname{arctanh}(v/2)\ge v/2$. The row bound at $\ell$
gives $v_i+v_j\le\gamma$. Hence the average of $w^2$ between
$\sqrt{v_i}$ and $\sqrt{v_j}$ is $(v_i+\sqrt{v_iv_j}+v_j)/3\le\gamma/2$.
Integration gives $|a_{i\ell}-a_{j\ell}|\ge
\sqrt2(1-\gamma/4)|\sqrt{v_i}-\sqrt{v_j}|$. Use
$\cos t\le e^{-t^2/2}$ in the product for $C_-$ and sum the squared
differences to obtain \eqref{eq:cosbounds}.

\end{proof}

\section{How much overlap can one neighbor contribute?}\label[appendix]{app:neighbor}

Here are the coefficients in \eqref{eq:sigma}. Put
\begin{align*}
 L_*&=\max\{(k-8)^2,(k-6+2q)^2-4D_*^2\},\qquad
 \kappa=\frac{3kh-ar}{2(2-q)},\\
 M_0&=\max\{(2-q)\kappa,-\kappa\},\qquad
 M_1=\sqrt{(3+(2-q)/2)/C}.
\end{align*}
Define
\begin{align}
 B_*&=C\min\ofc{\frac1{\sqrt{L_*}},\frac f{L_*}},&
 \sigma_j&=\sqrt{B_*\sqrt{2\gamma(e^{2\gamma}-1)}}M_j
 \quad(j=0,1).\label{eq:localconstants}
\end{align}
Equivalently the second bound in \eqref{eq:sigma} is
$\sqrt{2\gamma(e^{2\gamma}-1)}\,P_*$, where
$P_*=B_*(M_0+M_1\sqrt{A-x/\gamma})^2$.

\begin{proof}[Proof of \cref{lem:neighbor}]
Fix $\ell\ne i,j$ and abbreviate $\rho=\rho_\ell$, $\delta=\delta_\ell$,
$\xi=\xi_\ell$, $\eta=\eta_\ell$ as in \cref{app:rows}. The first bound on $|q_{i\ell}-q_{j\ell}|$ in
\eqref{eq:diff} is \eqref{eq:ellipse}. For the second take $P=B+kI$, $u=(e_i-e_j)/\sqrt2$
and $v=(P-(k+2q)I)u$. Since $u^\top Pu=k+2q$ and
$u^\top P^{-1}u=(1-h-r)/k$, Cauchy--Schwarz gives
\begin{align*}
    2(q_{i\ell}-q_{j\ell})^2=v_\ell^2
    \le(k+1)v^\top P^{-1}v
    =\frac{(k+2q)^2(k+1)}k D_+ .
\end{align*}
By \eqref{eq:triangle}, $(\rho+\delta)/2\ge k-6+2q$, and
$|\rho-\delta|\le4D_*$. Bounding the minimum and the product by their
expressions in the sum and difference gives
\begin{align}
  \min(\rho,\delta)\ge a_*,\qquad \rho\delta\ge L_* .\label{eq:exterior}
\end{align}
If $a_*>f$, then $v_{i\ell}\le\gamma f m_{i\ell}/a_*$, and similarly
at $j$. Summing and applying \eqref{eq:residual} gives $x\le\gamma f A/a_*$.

We next use $z_i$ and $\varepsilon_i$ from \eqref{eq:residual}. Write
$b_i'=2q_{i\ell}-1$, $b_j'=2q_{j\ell}-1$,
$z=(b_i'+b_j')/2$ and $w=(b_i'-b_j')/2$. Direct substitution gives
\begin{align*}
    R_i\defeq e_\ell^\top S_i z_i
       =\rho\xi-kh_i b_i'+\frac{ar-kth_i}{H}(b_j'+tb_i').
\end{align*}
Since $e_j^\top S_i z_i=0$, project $e_\ell$ off $e_j$ before
applying Cauchy--Schwarz in $S_i$. This gives
\begin{align*}
    R_i^2&\le\frac{\varepsilon_i}{C}V_i,\qquad
    V_i=3+2b_i'-(b_i')^2-\frac{(b_j'+tb_i')^2}{H},\\
    \frac{V_i+V_j}2&=3+2z-\frac{2z^2}{2-q}-\frac{w^2}{q(2-q)}.
\end{align*}
Averaging the two expressions for $R_i,R_j$ and collecting terms yields
\begin{align*}
    \frac{\rho\xi+\delta\eta}2
      =\kappa z+\kappa'\Delta w+\frac{R_i+R_j}2,\qquad
    \kappa=\frac{3kh-ar}{2(2-q)},\qquad
    \kappa'=\frac{k(1+q)}{2q(2-q)}.
\end{align*}
Now $-1\le z\le2-q$. By Cauchy--Schwarz and \eqref{eq:residual},
\begin{align*}
    \of{\kappa'\Delta w+\frac{R_i+R_j}2}^2
    &\le\of{A-\frac{x}{\gamma}}
          \of{\frac{(\kappa'w)^2}{F}+\frac{V_i+V_j}{2C}}
     \le\of{A-\frac{x}{\gamma}}\frac{3+(2-q)/2}{C}.
\end{align*}
Indeed $(\kappa')^2Cq(2-q)\le F$ reduces to
$3Ck^2\le16(k+1)^2$, so the terms in $w^2$ have nonpositive sum.
Also $2z-2z^2/(2-q)\le(2-q)/2$.

If both gates are active then
$\xi,\eta>0$, so $\rho\delta\xi\eta\le(\rho\xi+\delta\eta)^2/4$.
Since the geometric mean of the capped coefficients is at most
$\min\{\sqrt{\rho\delta},f\}$, dividing by $\rho\delta$ and using
$\rho\delta\ge L_*$ gives
\begin{align}
 \sqrt{v_{i\ell}v_{j\ell}}\le\gamma P_*.\label{eq:gatepair}
\end{align}
This inequality is
immediate if one gate is absent.

It remains to show $s_\ell\le\sigma(x)$ for \eqref{eq:sigma}.
Indeed $\tan a_{i\ell}=\sqrt{e^{2v_{i\ell}}-1}$. For the first bound use
concavity of $\log(e^{2v}-1)$ and $v_{i\ell}+v_{j\ell}\le\gamma$.
For the second, $F_0(v)=(e^{2v}-1)/(2v)=\int_0^1 e^{2vt}\,dt$
is log-convex by H\"older's inequality. Hence
$F_0(v_{i\ell})F_0(v_{j\ell})\le F_0(\gamma)F_0(0)=F_0(\gamma)$.
It follows that
$s_\ell\le2\sqrt{v_{i\ell}v_{j\ell}F_0(\gamma)}$.
Now use \eqref{eq:gatepair}.
\end{proof}

\subsection{Bounding the energy on an interval of gate strengths}

To use \eqref{eq:product} on an interval, take any common upper
bound $\sigma<1$ from \eqref{eq:sigma} on that interval.
For any $0<Z\le e^{-2x}$ with $2Z>\sigma$ we may lower bound the
right side of \eqref{eq:product} by $Z^2-\sigma ZK$ since $K\le1$. Write $T_0=\sigma Z$.
Suppose $x_-\le x\le x_+$ and $y\le y_+$. Take
\begin{align}
    Z=e^{-2x_+},\qquad
    c_+=\exp\of{-2(1-\gamma/4)^2(x_--y_+)_+}.
    \label{eq:cplus}
\end{align}
By \eqref{eq:JK} and \eqref{eq:cosbounds}, $J\ge Z$ and $J+K\le c_+$.
Combining $(c_+-K)^2\ge J^2\ge Z^2+K^2-T_0K$ with these bounds gives
\begin{align}
    K\le K_*\defeq\min\ofc{1-e^{-2y_+},\
            c_+-Z,\ \frac{c_+^2-Z^2}{2c_+-T_0}}.\label{eq:Kstar}
\end{align}
The denominator is positive since $c_+\ge Z>0$ and $\sigma<1$.

We can now lower bound the last two terms of \eqref{eq:refined}
by $d_pZ-GK_*$ or, for any $0\le\zeta\le1$, by
\begin{align}
    d_p Z\of{\sqrt{(1-\zeta^2)(1-\sigma^2/4)}-\zeta\sigma/2}
           -(G-\zeta d_p)_+K_*.\label{eq:support}
\end{align}
For the latter, $J$ is at least the norm of
$(K-T_0/2,Z\sqrt{1-\sigma^2/4})$. Its inner product with
$(\zeta,\sqrt{1-\zeta^2})$ is a lower bound on that norm.
Substitute this bound for $J$ and minimize the resulting affine
function over $0\le K\le K_*$.

\section{The interval calculation}\label[appendix]{app:check}

\begin{proof}[Proof of \cref{lem:certificate}]
We prove both inequalities of \eqref{eq:scalar} uniformly over the
domain in \cref{sec:finish}. Since $h_*<1/8$ it suffices to cover
\begin{align*}
    (q,r,h)\in[0,2]\times[-1/2,1/2]\times[0,1/8].
\end{align*}
We relax all the column tests to the finite subset
\begin{align*}
 1000\Lambda=\{0,25,50,80,115,150,190,230,280,340,410,500,610\}.
\end{align*}
Restricting \eqref{eq:XL} and \eqref{eq:ymax} to $\Lambda$ can only
increase the bounds on $X,L,y_+$. A larger $L$ can only decrease
$\pi_{ij}$, and $Q_5$ is unchanged. The verifier therefore proves
a sufficient inequality. In this appendix we use $X,L,y_+$ for the
relaxed bounds. Write $d_\lambda=(1+\lambda)^2-\tau_\lambda$.
The value $\lambda=0$ alone gives $X\le\gamma A$ and $L\le A$.

\paragraph{Exact constants.}
We interpret terminating decimals as exact rationals. The verifier uses
$\mu=134384/10^6$ and tests the slightly stronger inequality with
\begin{align*}
 \widehat\alpha=\frac{757580}{10^6}>\alpha=\ratio+4\epsilon .
\end{align*}
Since $q\ge0$, this also proves the required bound with $\alpha$.
The file \texttt{verification/certificate.cpp} encloses these constants
before applying the tests below.

\paragraph{Testing a box.}
Discard a box if one of $h>h_*$, $D_+<0$, $D_-<0$, $A<0$ or
$N>d(h)$ holds throughout. Otherwise compute a lower bound on $p$ from
\eqref{eq:den} and \eqref{eq:kernel}. For a nonnegative lower bound
on $N$ use the upper bound on the denominator, and for a negative one
use the lower bound. Test $Q_5\ge0$ using \eqref{eq:Q5}, including
pairs of weight zero. Failure to certify this inequality requires
subdivision. In any nonnegative quotient such as $d_1^2/H$, a zero
lower bound is valid on boxes meeting a singular endpoint.

Next bound $\pi_{ij}$ from below by \eqref{eq:initial} and
\eqref{eq:pi}, initially with $L\le A$. In $m^+_{ij}/(m^+_{ij}+L)$
use the lower bound on $m^+_{ij}$ in both places and an upper bound
on $L$. Use zero if the lower numerator is zero. The increase in
\eqref{eq:pi} is allowed only if the entire box has $q>3/2$.
Let $\underline\pi$ denote the resulting lower bound. For any lower
bound $\underline E$ on $\mathcal V(q,r,h)$ we test
\begin{align}
    (1-\mu)\underline E+\frac{\mu}{2}(1+3\underline\pi)
        \ge \widehat\alpha\,\overline q,\label{eq:test}
\end{align}
where $\overline q$ is the upper endpoint of the box. The code moves
$R_{\rm loss}$ to the right side after dividing by $1-\mu$.
First use \eqref{eq:basic} with $X=\gamma A$. Then compute all
$Y_\lambda$ using \eqref{eq:A}, discarding the box if any has negative
upper bound. Tighten $X,L$ by \eqref{eq:XL} and retry the test.

\paragraph{Resolving the remaining boxes.}
Use the additional bound on $x$ following \eqref{eq:exterior} when
applicable. Given an interval $[x_-,x_+]$ for $x$, compute
\begin{align*}
    y_+=\min\ofc{x_+,\min_{\lambda\in\Lambda\setminus\{0\}}
           \frac{Y_\lambda-\tau_\lambda x_-}{d_\lambda}} .
\end{align*}
This bounds \eqref{eq:ymax} throughout the interval. If $y_+<0$ or
$c_+<Z$ in \eqref{eq:cplus}, the interval is infeasible. Otherwise
use \eqref{eq:refined} with $X=x_+$, \eqref{eq:Kstar} and
\eqref{eq:support}. For $d_p>0$ choose $\zeta$ near
\begin{align*}
    \min\ofc{1,\frac{G}{d_p},
        \frac{(K_*-T_0/2)_+}{\sqrt{Z^2+K_*^2-T_0K_*}}}.
\end{align*}
Every $\zeta\in[0,1]$ is valid. For speed, first try $c_+=1$ and
omit the bound involving $y_+$ in \eqref{eq:Kstar}. We use a lower
bound on $Z$, an upper bound on $\sigma$, and check $2Z>\sigma$.

Try $[0,X]$ with $\sigma=e^\gamma-1$. If necessary let $\widehat A$
be the upper bound on $A$ and cover the range of
$e=\widehat A-x/\gamma$ from $\max(0,\widehat A-X/\gamma)$ to
$\widehat A$. A subinterval $[l,u]$ gives
\begin{align*}
    x_-=\gamma(\widehat A-u),\qquad
    x_+=\min\{X,\gamma(\widehat A-l)\}.
\end{align*}
Use $u$ for $A-x/\gamma$ in \eqref{eq:gatepair} and use $x_-$
in \eqref{eq:delta} to refine \eqref{eq:direct}. The initial step is
$1/128$. A success doubles the next step size. On failure the code
can try half the step or return to subdivision in $(q,r,h)$. This test passes only if the entire range is
covered. Otherwise subdivide the original box in all three coordinates.

\paragraph{Arithmetic and coverage.}
The program uses integer endpoints in units of $2^{-40}$, with
signed 128-bit intermediate products and outward rounding. Square
roots are corrected by exact integer comparisons. The following
bounds cover the nonalgebraic operations.
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=3pt]
    \item In \eqref{eq:kernel} use $3.1415926535<\pi<3.1415926536$,
    which follows by taking twelve terms of the alternating series in
    $\pi=16\arctan(1/5)-4\arctan(1/239)$ and bounding the next term.
    Keep the first 52 coefficients. For $u\ge0$ drop the tail. For
    $u<0$ put its entire mass on $u^{105}$. Both polynomials lower
    bound the series. On a grid of spacing $2^{-14}$ use left
    tangents on the convex positive side and secants on the concave
    negative side.
    \item For $e^{-t}$ on $[0,1]$ the degree 14 Taylor polynomial
    is an upper bound with error at most $1/15!<2^{-40}$.
    Use a grid of spacing $2^{-15}$ and
    $1-s\le e^{-s}\le1-s+s^2/2$ for the remainder of a cell.
    \item For $\sin t$ on $[-1,1]$ use monotonicity and the degree
    15 polynomial with error at most $1/16!<2^{-40}$. Evaluating
    $\sin(\pi/2-2\theta)$ gives both $\beta$ and the positive
    $\sin(2\theta)$.
\end{itemize}

The initial partition has $64\cdot128\cdot16=131072$ closed boxes.
Each subdivision replaces a box by its eight closed children. The
verifier stops with an error if it reaches depth 22 with an unresolved
box. Running \texttt{bash verification/verify.sh} gives the following
counts, including internal nodes in the total.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Visited & Infeasible & Basic bound & Refined bound & Maximum depth\\
\midrule
47,709,944 & 279,334 & 408,453 & 41,074,798 & 9\\
\bottomrule
\end{tabular}
\end{center}
Thus every leaf is infeasible or satisfies both required inequalities.
The boxes cover the stated domain, so this proves \eqref{eq:scalar}.
\end{proof}

\Needspace{12\baselineskip}
\section{Deterministic implementation and precision}\label[appendix]{app:implementation}

We normalize the weights to sum to one and bound the two errors in \cref{thm:main}.

\paragraph{Optimization.}
Delete the duplicate center row and column in the Schur form
of \eqref{eq:star}. At $q_{ij}=1/2$ for $i\ne j$ the resulting matrices
are $\diag(1,3,\ldots,3)$. Perturbing each score by at most $1/(20n)$
preserves diagonal dominance and all scalar constraints. This gives an
inner ball of inverse-polynomial radius, while \eqref{eq:box} gives a
polynomial outer radius. Standard SDP optimization followed by a small
mixture toward this interior point yields a feasible near optimum with
$0<q_{ij}<2$ in polynomial time~\cite{groetschel1993}. The matching polytope and polynomial-time weighted matching
algorithm are standard~\cite{edmonds1965,groetschel1993}.

\begin{proof}[Proof of \cref{lem:det}]
We use an internal tolerance $\epsilon$ that is a sufficiently small
constant times the requested accuracy (capped at $1/2$).

By \eqref{eq:energy} the energy as a function of the planar directions is
\begin{align*}
    F(n_1,\ldots,n_n)=a-\sum_{i<j}b_{ij}n_i\cdot n_j,\qquad
    n_i=\Gamma u_i/\norm{\Gamma u_i},\qquad \sum_{i<j}|b_{ij}|\le1.
\end{align*}
Indeed each unweighted pair energy is affine in the dot product and lies
in $[0,2]$ at both endpoints. To avoid normalizing near zero, replace
$n_i$ by $f(\Gamma u_i)$ with $f(x)=x/\sqrt{\norm x^2+\epsilon^2}$,
where $0<\epsilon<1$. This map takes values in the unit disk, is
$1/\epsilon$-Lipschitz and changes a normalized vector by at most
$\epsilon/\norm x$. A standard planar Gaussian has mean reciprocal norm
$\sqrt{\pi/2}$, so the expected loss is at most $2\epsilon\sqrt{\pi/2}$.

Fix the $2n$ entries of $\Gamma$ successively. The conditional mean of
the disk energy as a function of the next entry lies in $[0,2]$ and
is $2/\epsilon$-Lipschitz. Truncate a standard Gaussian at $\pm10n/\epsilon$
and round to mesh $\epsilon^2/(100n)$. By Chebyshev's inequality the
tail probability is at most $\epsilon^2/(100n^2)$. Thus some grid point
preserves the current mean up to $O(\epsilon/n)$. Evaluate the conditional
mean at each point to this accuracy and take the best.

For each pair the conditional law of $(\Gamma u_i,\Gamma u_j)$ is
Gaussian in four dimensions. Its covariance square root has norm at
most $\sqrt2$ since $u_i,u_j$ are unit vectors. Apply the same grid
to four independent standard Gaussians before this linear map and
translation. This costs $O(\epsilon/n)$ by the same estimates and takes
time polynomial in $n,1/\epsilon$ since the dimension is fixed. The normal
density has bounded derivative, so quadrature gives the cell probabilities
to total error $O(\epsilon/n)$. The $2n$ choices lose $O(\epsilon)$ in all.

Finally a disk vector $v$ is the mean of $\pm v/\norm v$ with probabilities
$(1\pm\norm v)/2$. Set lengths below $\epsilon$ to zero at cost at most
$2\epsilon$, using any diameter at zero. Independent choices preserve
$F$ in expectation by bilinearity. Fix their signs by conditional
expectation to obtain unit vectors $(\sin\phi_i,\cos\phi_i)$. 

\paragraph{Precision.}
The spectrum of $B+kI$ lies in $[k-8,k+3n]$, and the squared row norms
in \cref{app:projection} exceed $5/k$. Thus the inverse square root and
normalized rows are computable to inverse-polynomial error in polynomial
time. Approximating each $u_i$ within $\epsilon^2$ in norm before
conditioning changes the expected disk energy by $O(\epsilon)$ by
Lipschitz continuity and $\E\norm{\Gamma v}^2=2\norm v^2$.
Use rational approximations of norm at most one. Adding $\epsilon^4 I/n^2$
to the conditional covariance before taking its square root keeps
eigenvalues away from zero. This adds Gaussian noise of standard
deviation $\epsilon^2/n$, so the cost is $O(\epsilon/n)$ per step.

Near zero, double the precision bits to compute $\sin a_{ij}=\sqrt{1-e^{-2v_{ij}}}$.
By telescoping, $O(\epsilon/n^2)$ error per gate changes the energy by
$O(\epsilon)$ since $\norm{H_G}\le2$. Compare the energies to the same
accuracy. All losses are $O(\epsilon)$ in the normalized problem.
Rescale by $W$ to obtain the claim.
\end{proof}

\end{document}